\documentclass[10pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{xcolor}
\definecolor{linkteal}{RGB}{0,83,105}
\usepackage[colorlinks=true,linkcolor=linkteal,citecolor=linkteal,
  urlcolor=linkteal]{hyperref}

\newtheoremstyle{result}{6pt}{6pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{terms}{6pt}{6pt}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{terms}
\newtheorem{defn}[thm]{Definition}
\newtheorem{notation}[thm]{Notation}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathcal{R}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\Rows}{Rows}
\DeclareMathOperator{\lo}{lo}
\DeclareMathOperator{\hi}{hi}

\title[Ladders in real-valued trees]{Ladders in real-valued trees}
\author{}
\date{}

\begin{document}

\begin{abstract}
We prove that a real-valued tree of height \(2^{60+k}\) forces a ladder
of length \(k\) at half the separation, with arbitrary thresholds at the
nodes. The required height is at most \( (2+o(1))2^k\).
The proof uses a discounted tree mass and a halving argument to join
chains in opposite subtrees.
\end{abstract}

\maketitle
\markboth{Ladders in real-valued trees}{Ladders in real-valued trees}

\section{Trees and ladders}\label{sec:trees}

Conant and Terry ask in \cite[Question~3.3]{CT26} whether a tree of
height \(\lceil C2^k\rceil\) and separation \(2\delta\) forces a ladder
of length \(k\) and separation \(\delta\), for an absolute constant
\(C\). The threshold may vary from node to node.

For a positive integer \(h\), write
\(\RR_h=\{0,1\}^{<h}\) for the rows of the binary tree and
\(\FF_h=\{0,1\}^h\) for its leaves. We write \(v\preceq w\) when
\(v\) is a prefix of \(w\), and denote concatenation by juxtaposition.
For a string \(v\) of length at most \(h\), let
\[
 \Rows(v)=\{\sigma\in\RR_h\mid v\preceq\sigma\},
 \qquad
 \Cone(v)=\{\eta\in\FF_h\mid v\preceq\eta\}.
\]
For a row \(\sigma\), put \(L(\sigma)=\Cone(\sigma0)\) and
\(R(\sigma)=\Cone(\sigma1)\). All logarithms are to base \(2\)
unless denoted by \(\ln\).

\begin{defn}[{\cite[Definitions~1.2, 1.4(1) and~2.8]{CT26}}]\label{defn:real}
Let \(f\colon X\times Y\to[0,1]\) and \(\delta>0\).
An \emph{\((h,2\delta)\)-tree} for \(f\) consists of
\(x_\sigma\in X\), \(r_\sigma\in[0,1]\) for \(\sigma\in\RR_h\)
and \(y_\eta\in Y\) for \(\eta\in\FF_h\), satisfying
\[
 f(x_\sigma,y_\eta)\le r_\sigma\quad(\eta\in L(\sigma)),
 \qquad
 f(x_\sigma,y_\eta)\ge r_\sigma+2\delta\quad(\eta\in R(\sigma)).
\]
The tree is uniform if all the \(r_\sigma\) are equal.
A \emph{\((k,\delta)\)-ladder} for \(f\) consists of
\(a_i\in X\), \(b_i\in Y\) and \(s_i\in[0,1]\) for \(1\le i\le k\)
such that
\[
 f(a_i,b_j)\ge s_i+\delta\quad(i\le j),
 \qquad
 f(a_i,b_j)\le s_i\quad(i>j).
\]
Let \(T(k)\) be the least height \(h\) for which the existence of
such a tree implies the existence of such a ladder for every \(f\)
and every \(\delta>0\).
\end{defn}

\begin{defn}\label{defn:binary}
A \emph{Hodges tree relation} of height \(h\) is a map
\(E\colon\RR_h\times\FF_h\to\{0,1\}\) such that
\(E(\sigma,\eta)=b\) whenever \(\sigma b\preceq\eta\).
A \emph{one-sided \(k\)-ladder} consists of rows
\(\sigma_1,\ldots,\sigma_k\) and leaves \(\eta_1,\ldots,\eta_k\)
with \(E(\sigma_i,\eta_j)=1\) if and only if \(i\le j\).
Each row must satisfy at least one of the two conditions
\[
 \{\eta_j\mid j<i\}\subseteq L(\sigma_i)
 \quad\text{(lower)},\qquad
 \{\eta_j\mid j\ge i\}\subseteq R(\sigma_i)
 \quad\text{(upper)}.
\]
\end{defn}

\begin{thm}\label{thm:main}
For \(0<\epsilon\le1\) put
\[
 k_\epsilon=
 \max\left\{61,\,
  1+\left\lfloor\frac{71+16\log(1/\epsilon)}{3}\right\rfloor
 \right\},
\]
and for \(\epsilon>1\) put \(k_\epsilon=k_1=61\).
Let \(h,k\ge1\) be integers. Assume that \(h\ge2^{60+k}\), or that
\(k\ge k_\epsilon\) and \(h\ge(2+\epsilon)2^k\) for some
\(\epsilon>0\). Then
\begin{enumerate}
\item every Hodges tree relation of height \(h\) has a one-sided
\(k\)-ladder,
\item for every \(\delta>0\), every \(f\colon X\times Y\to[0,1]\)
admitting an \((h,2\delta)\)-tree admits a \((k,\delta)\)-ladder.
\end{enumerate}
Consequently,
\[
 T(k)\le 2^{60}2^k\quad(k\ge1),
 \qquad
 \limsup_{k\to\infty}\frac{T(k)}{2^k}\le2.
\]
\end{thm}

Thus \(C=2^{60}\) answers \cite[Question~3.3]{CT26}.
The paper \cite[Theorems~1.3 and~1.4]{MT26} reports the stronger upper
bound \(2^k+Ck^3 2^{k/2}\) and a lower bound of \(2^{(k-6)/8}\).

\begin{proof}[Reduction to the binary assertion of Theorem~\ref{thm:main}]
Given the tree, set
\[
 E(\sigma,\eta)=1
 \quad\Longleftrightarrow\quad
 f(x_\sigma,y_\eta)\ge r_\sigma+\delta.
\]
The two tree inequalities give the prescribed values on both child
cones. Since \(R(\sigma)\ne\varnothing\), we have
\(r_\sigma+2\delta\le1\). In particular, the hypothesis is empty
for \(\delta>1/2\).

Take a one-sided ladder and put \(a_i=x_{\sigma_i}\),
\(b_j=y_{\eta_j}\). For a lower row take \(s_i=r_{\sigma_i}\).
The earlier columns satisfy the tree inequality on the left, and the
remaining columns have value at least \(s_i+\delta\) by the definition
of \(E\). For every other row take \(s_i=r_{\sigma_i}+\delta\in[0,1]\).
The earlier columns have value strictly below \(s_i\), and the upper
condition puts every remaining column in the right cone, where the
value is at least \(s_i+\delta\).

This proves the real-valued assertion from the binary one. The two
height bounds give \(T(k)\le2^{60+k}\) for all \(k\) and
\(T(k)\le\lceil(2+\epsilon)2^k\rceil\) for \(k\ge k_\epsilon\).
Taking the upper limit and then letting \(\epsilon\) decrease to zero
gives the stated asymptotic bound.
\end{proof}

The binary proof keeps an extra column at the beginning of a ladder.
Section~\ref{sec:mass} introduces the resulting chains and a mass for
restrictions of the tree. In Section~\ref{sec:junction} we join chains
across a branch to obtain simultaneous bounds on their lengths in one
child. Section~\ref{sec:recurrence} sums the costs of these restrictions
by counting binary words. Section~\ref{sec:estimates} chooses the
discount.

\section{Chains and discounted mass}\label{sec:mass}

Fix a Hodges tree relation \(E\) of height \(h\ge1\). We shall restrict
its rows and columns independently.

\begin{defn}\label{defn:chains}
A \emph{one-sided \(r\)-chain} has rows \(\rho_1,\ldots,\rho_r\)
and columns \(\zeta_0,\ldots,\zeta_r\). The entry rule and the two
side conditions of Definition~\ref{defn:binary} now include column
\(0\). Thus \(E(\rho_i,\zeta_j)=1\) exactly when \(j\ge i\).
A chain is \emph{lower} or \emph{upper} if every row satisfies the
corresponding condition. A single column is a \(0\)-chain of both
kinds.

A chain lies in \((W,Z)\), where \(W\subseteq\RR_h\) and
\(Z\subseteq\FF_h\), if its rows belong to \(W\) and its columns to
\(Z\). Write \(\lo(W,Z)\), \(\hi(W,Z)\) and \(V(W,Z)\) for the
largest lengths of lower, upper and one-sided chains, respectively,
with value zero if no positive length occurs.
\end{defn}

All three lengths decrease weakly under restriction. Rows
\(d+1,\ldots,d+r\) together with columns \(d,\ldots,d+r\) of a chain
form an \(r\)-chain after subtracting \(d\) from the indices. The
entry rule is unchanged, and each required set of columns is a subset
of the original one. Deleting column \(0\) from an \(r\)-chain gives
a one-sided \(r\)-ladder, since this only removes a column from the
lower conditions. Hence a chain of length at least \(k\) gives a
one-sided \(k\)-ladder.

\begin{defn}\label{defn:mass}
Fix \(1/2<\lambda<1\) and put
\(A=A_\lambda=\log(\lambda/(1-\lambda))\).
The \emph{discounted mass} \(m_v=m_v^\lambda(W,Z)\) is defined from
the leaves upwards. Set \(m_\eta=\ind_Z(\eta)\) at a leaf and
\[
 m_v=\max\{m_{v0},m_{v1},
             \lambda\ind_W(v)(m_{v0}+m_{v1})\}
 \qquad(v\in\RR_h).
\]
Write \(M(W,Z)=m_{\varnothing}^\lambda(W,Z)\).
\end{defn}

The recursion uses only \(W\cap\Rows(v)\) and \(Z\cap\Cone(v)\)
below \(v\). It is nondecreasing in both sets, and
\(m_v\ge m_w\) for \(v\preceq w\). Thus \(m_v=0\) if its cone
contains no leaf of \(Z\), and \(m_v\ge1\) otherwise. On the full
tree the two children have equal mass at each branching, so
\(m_v=(2\lambda)^{h-|v|}\). If \(W\subseteq\Rows(v)\) and
\(Z\subseteq\Cone(v)\), then \(M(W,Z)=m_v(W,Z)\), since every
proper prefix of \(v\) lies outside \(W\) and its other child has
mass zero.

\begin{lem}\label{lem:mass}
The following properties hold at every \(v\).
\begin{enumerate}
\item For any two row sets,
\[
 m_v(W_1\cup W_2,Z)\le m_v(W_1,Z)m_v(W_2,Z).
\]
\item If \(m_v>1\), there is an \emph{apex}
\(u\in W\cap\Rows(v)\) with
\[
 m_v=m_u=\lambda(m_{u0}+m_{u1}),\qquad
 m_{ub}\ge 2^{-A}m_v>0\quad(b=0,1).
\]
The row \(u\) with any two columns in \(Z\), one from each child
cone in order, is both a lower and an upper \(1\)-chain.
\item If \(m_v>0\), there is a probability measure \(\mu\) on
\(Z\cap\Cone(v)\) such that
\(m_v(W,Z')\ge m_v(W,Z)\mu(Z')\) for every \(Z'\subseteq Z\).
\end{enumerate}
\end{lem}

\begin{proof}
For the first assertion write \(m^{(i)}=m^\lambda(W_i,Z)\).
At a leaf the indicator equals its square. Inductively each child
mass for the union is at most \(m^{(1)}_v m^{(2)}_v\).
If \(v\in W_i\), let \(j\) be the other index. The branching option
for the union is at most
\[
 \lambda\sum_{b=0}^1m^{(i)}_{vb}m^{(j)}_{vb}
 \le m^{(j)}_v\lambda\sum_{b=0}^1m^{(i)}_{vb}
 \le m^{(j)}_v m^{(i)}_v.
\]
This covers every option in the recursion.

Starting at \(v\), follow a child of equal mass whenever possible.
A leaf has mass at most \(1\), so if \(m_v>1\) the walk ends at a
row \(u\) where branching strictly exceeds both child masses. Hence
\(u\in W\) and \(m_{ub}=m_v/\lambda-m_{u(1-b)}
\ge(1/\lambda-1)m_v=2^{-A}m_v\).
Both cones meet \(Z\), and the prescribed entries at \(u\) give the
two side conditions.

For the measure, fix a maximizing option at every row in the
recursion for \((W,Z)\). Keeping these choices fixed expresses
\(m_v\) as a nonnegative linear combination of the leaf indicators
in its cone. Write \(w_\eta\) for their coefficients. On replacing
\(Z\) by \(Z'\subseteq Z\), the maximum is at least the value of
these fixed choices, namely
\(\sum_{\eta\in Z'\cap\Cone(v)}w_\eta\).
The weights on \(Z\cap\Cone(v)\) sum to \(m_v\), so division by
\(m_v\) gives the required measure.
\end{proof}

\section{Joining chains across a branch}\label{sec:junction}

The purpose of this section is to decrease the two bounds on pure
chains while retaining enough mass in one child to continue the
argument.

\begin{notation}\label{not:cost}
Fix an integer \(S\ge1\). Put
\[
 t=\lceil\log(h+1)\rceil,\qquad N=1+St,\qquad
 L(h,S)=2\lceil\log(S+1)\rceil+2NS(t+1),\qquad
 K=A+1+L(h,S).
\]
Thus \(L(h,S)=O(S^2\log^2(h+1))\).
\end{notation}

\begin{lem}\label{lem:junction}
Let \(1\le P,Q\le S\) be integers with \(P+Q\ge S+2\).
Assume that
\[
 \lo(W,Z)\le P,\qquad \hi(W,Z)\le Q,\qquad V(W,Z)\le S,
 \qquad M(W,Z)>1.
\]
Let \(u\) be an apex for the root and put
\(W_b=W\cap\Rows(ub)\), \(Z_b=Z\cap\Cone(ub)\) for \(b=0,1\).
There are a side \(b\), a leaf \(z_*\in Z_{1-b}\), a nonempty
\(Z'\subseteq Z_b\) and integers \(0\le i<P\), \(0\le j<Q\)
with \(i+j\le S-1\) such that, for
\(W^c=\{\rho\in W_b\mid E(\rho,z_*)=c\}\),
\[
 M(W_b,Z')\ge 2^{-K}M(W,Z),\qquad
 \lo(W^1,Z')\le i,\qquad \hi(W^0,Z')\le j.
\]
\end{lem}

\begin{proof}
By Lemma~\ref{lem:mass} and localization,
\(M_b=M(W_b,Z_b)=m_{ub}(W,Z)\ge2^{-A}M(W,Z)\).
In particular both \(Z_b\) are nonempty. First fix two leaves
\(x_0\in Z_0\), \(x_1\in Z_1\), which we call anchors.
Write \(\bar b=1-b\).

\medskip
\noindent\textbf{Step 1.}
We select families of row tuples at each anchor by repeated halving.
For each side \(b\) and each \(0\le r\le S\), consider the following
two families of \(r\)-tuples of rows in \(W_b\).
A lower candidate admits columns in \(Z_b\) witnessing a lower
\(r\)-chain with first column \(x_b\), and all its rows read
\(x_{\bar b}\) as \(1\). An upper candidate admits columns in \(Z_b\)
witnessing an upper \(r\)-chain with last column \(x_b\), and all its
rows read \(x_{\bar b}\) as \(0\).

Every row of a lower chain is a proper prefix of its first column,
which belongs to the left cone of every row. For an upper chain the
last column belongs to every right cone. Each family therefore has
at most \(h^r\le h^S\) members.

A test on side \(b\) is a tuple of at most \(S\) rows in
\(\Rows(u\bar b)\) that are proper prefixes of \(x_{\bar b}\).
The empty tuple is allowed. A candidate passes a test if it has
witnessing columns \(\zeta_0,\ldots,\zeta_r\) such that
\[
 E(\tau,\zeta_n)=E(\tau,x_b)
 \quad\text{for every row \(\tau\) of the test and every \(0\le n\le r\)}.
\]
The witnesses may depend on the test. Every opposite candidate is
itself a test, by the prefix observation.

While the family is nonempty and some test is passed by at most half
its members, record such a test and discard all members that fail it.
Fix the choices for each family. After \(N\) discards of this kind
the size is at most \(h^S2^{-N}<1\), since
\(2^N\ge2(h+1)^S\). Thus either the family becomes empty, in which
case every original candidate fails some recorded test, or every
test is passed by a strict majority of the remaining family.
Call the level surviving in the latter case.

At level zero the unique empty tuple, witnessed by \(x_b\), passes
every test. Let \(p_b\) and \(q_b\) be the largest surviving lower
and upper levels, respectively.

\medskip
\noindent\textbf{Step 2.}
Joining the surviving families in the two possible orders gives
\begin{equation}\label{eq:joins}
 \begin{gathered}
 p_0\le P-1,\qquad q_1\le Q-1,\qquad p_1\le P,\qquad q_0\le Q,\\
 p_0+q_1\le S-1,\qquad p_1+q_0\le S.
 \end{gathered}
\end{equation}
The bounds \(p_1\le P\) and \(q_0\le Q\) follow from the witnessing
chains. To a lower witness on side \(0\) append the row \(u\) and
the column \(x_1\). Every old row reads \(x_1\) as \(1\), and all
the old columns belong to \(L(u)\). This extends the lower chain
by one. To an upper witness on side \(1\) prepend the row \(u\)
and the column \(x_0\). Every old row reads \(x_0\) as \(0\), and
all the old columns belong to \(R(u)\). This extends the upper
chain by one. Both extensions include the case of a single
witnessing column.

Pair the remaining lower family of length \(p=p_b\) with the
remaining upper family of length \(q=q_{\bar b}\). For each fixed
upper tuple, fewer than half the lower tuples fail it. Counting
pairs, fewer than half of all pairs fail in this direction.
The reverse direction also excludes fewer than half of all pairs.
Choose a pair \(\rho,\tau\) passing each other's tests, with
respective witnesses \(\alpha_0,\ldots,\alpha_p\) and
\(\beta_0,\ldots,\beta_q\). Since \(\alpha_0=x_b\) and
\(\beta_q=x_{\bar b}\), the two tests give
\[
 E(\tau_j,\alpha_n)=E(\tau_j,x_b)=0,\qquad
 E(\rho_i,\beta_m)=E(\rho_i,x_{\bar b})=1
\]
for all the indicated rows and columns.

For \(b=0\), take the rows \(\rho,u,\tau\) in order and the columns
\(\alpha_0,\ldots,\alpha_p,\beta_0,\ldots,\beta_q\).
The row \(u\) has index \(p+1\), with all earlier columns on its
left and all remaining columns on its right. The lower rows retain
their earlier columns. Both indices in the upper chain increase by
\(p+1\), so each upper row retains its required final segment.
The cross entries just computed give a one-sided
\((p+1+q)\)-chain.

For \(b=1\), omit \(u\) and take the rows \(\rho,\tau\) with columns
\(\alpha_0,\ldots,\alpha_p,\beta_1,\ldots,\beta_q\).
The column \(\alpha_p\) now occupies position \(p\).
Every \(\tau_j\) reads all the \(\alpha_n\) as \(0\), and its
columns of index at least \(p+j\) are precisely
\(\beta_j,\ldots,\beta_q\), still in \(R(\tau_j)\).
Each \(\rho_i\) retains its lower condition and reads every appended
column as \(1\). This gives a one-sided \((p+q)\)-chain.
The descriptions allow empty row tuples, with no appended
\(\beta\)-columns in the second join when \(q=0\).
The bound on \(V\) proves the last two inequalities of
\eqref{eq:joins}.

\medskip
\noindent\textbf{Step 3.}
We choose one side and make both length bounds hold on a common
set of columns. Call side \(b\) good for the anchor pair if
\(p_b<P\), \(q_b<Q\) and \(p_b+q_b\le S-1\).
If \(q_0=Q\), then \(p_1\le S-Q\le P-2\) and
\(p_1+q_1\le S-Q+Q-1\), so side \(1\) is good.
If \(p_1=P\), then \(q_0\le S-P\le Q-2\) and
\(p_0+q_0\le P-1+S-P\), so side \(0\) is good.
Otherwise both sides satisfy the individual strict bounds.
Their two sums add to
\((p_0+q_1)+(p_1+q_0)\le2S-1\), so at least one side is good.

Take the measures \(\mu_b\) of Lemma~\ref{lem:mass} on \(Z_b\).
Under \(\mu_0\times\mu_1\) some side \(b\) is good with probability
at least \(1/2\). Averaging over the opposite anchor gives a fixed
\(z_*\in Z_{\bar b}\) for which the set \(G\) of good anchors on
side \(b\) has \(\mu_b(G)\ge1/2\).

For \(z\in G\) write \(i(z)=p_b\), \(j(z)=q_b\) for the pair
\(z,z_*\). The lower level \(i(z)+1\) and the upper level \(j(z)+1\)
are at most \(S\) and both have been eliminated. Retain their two
lists of recorded tests, padding each to \(N\) tests with empty
tuples. Each test row is a prefix of the fixed leaf \(z_*\), hence
is determined by its length in \(\{0,\ldots,h-1\}\).
Encode a test in \(S\) positions using these lengths and a blank
symbol. Attach to each occupied position the bit \(E(\tau,z)\)
for its row \(\tau\), and to every blank the bit zero.

Label \(z\) by \(i(z),j(z)\) and the two encoded lists with their
bits. There are at most
\[
 (S+1)^2(h+1)^{2NS}2^{2NS}\le 2^{L(h,S)}
\]
labels. Some class \(Z'\subseteq G\) has measure at least
\(2^{-1-L(h,S)}\). Thus
\(M(W_b,Z')\ge M_b\mu_b(Z')\ge2^{-K}M(W,Z)\).
Write \(i,j\) for the common lengths on \(Z'\).

Split \(W_b\) according to its value on \(z_*\) as in the
statement. If a lower chain in \((W^1,Z')\) has length at least
\(i+1\), take its first \(i+1\) rows and first \(i+2\) columns.
The rows are a candidate at the eliminated lower level of their
first column. If an upper chain in \((W^0,Z')\) has length at least
\(j+1\), take its last \(j+1\) rows and last \(j+2\) columns.
These rows are a candidate at the eliminated upper level of their
last column.

In either case the indicated endpoint is the local anchor, and the
row class gives the prescribed value on the opposite anchor.
All the witnessing columns have the same label as the local anchor.
The length entries therefore specify the same test rows for every
column, and the accompanying bits give the same value on each of
these rows. The displayed chain itself witnesses passage of every
recorded test. This contradicts elimination of the candidate and
proves both bounds.
\end{proof}

\section{A truncated Pascal recurrence}\label{sec:recurrence}

We count the reductions of the two pure chain bounds by binary
words. A separate term will account for the cost of
Lemma~\ref{lem:junction}.

\begin{notation}\label{not:words}
For nonnegative integers \(p,q\), let \(C_S(p,q)\) count the binary
words of length at most \(S-1\) having fewer than \(p\) letters \(1\)
and fewer than \(q\) letters \(0\). Put
\(e_S(p,q)=\max\{p+q-S-1,0\}\).
\end{notation}

\begin{lem}[Truncated Pascal inequality]\label{lem:pascal}
For integers \(0\le i<p\), \(0\le j<q\) with \(i+j\le S-1\),
\[
 1+C_S(i,q)+C_S(p,j)\le C_S(p,q).
\]
\end{lem}

\begin{proof}
Write \(C=C_S\). If \(p+q\le S+1\), the two letter bounds already
give length at most \(p+q-2\le S-1\). Splitting off the empty word
and sorting the others by their first letter gives
\(C(p,q)=1+C(p-1,q)+C(p,q-1)\). Monotonicity gives the inequality.

Suppose that \(p+q\ge S+2\). By monotonicity we may increase \(i,j\)
until \(i+j=S-1\), since their respective upper bounds \(p-1,q-1\)
sum to at least \(S\). Let \(U(x)\) count the words of length less
than \(S\) with at least \(x\) letters \(1\). Interchanging the
letters gives the corresponding count for zeros. When \(x+y\ge S\)
the two excluded sets are disjoint, so
\(C(x,y)=2^S-1-U(x)-U(y)\).

Append a \(1\) to a word counted by \(U(x)\) and pad it on the right
with zeros to length \(S\). The last \(1\) recovers the appended
letter, giving a bijection onto the length-\(S\) words with at least
\(x+1\) ones. Hence
\[
 U(i)=\sum_{d=i+1}^S\binom Sd,\qquad
 U(j)=\sum_{d=S-i}^S\binom Sd=\sum_{d=0}^i\binom Sd.
\]
Since \(i+q,p+j\ge S\), the disjoint-set formula applies to all
three counts. Their difference
\(1+C(i,q)+C(p,j)-C(p,q)=2^S-U(i)-U(j)\) is zero.
\end{proof}

\begin{prop}\label{prop:recurrence}
Let \(0\le P,Q\le S\) be integers. If
\(\lo(W,Z)\le P\), \(\hi(W,Z)\le Q\) and \(V(W,Z)\le S\), then
\[
 M(W,Z)\le 2^{\,2A C_S(P,Q)+K e_S(P,Q)}.
\]
Consequently, if \(k\ge2\) and \(E\) has no one-sided \(k\)-ladder,
then for every \(1/2<\lambda<1\),
\begin{equation}\label{eq:height}
 h\log(2\lambda)
 \le 2A_\lambda(2^{k-1}-1)
       +(A_\lambda+1+L(h,k-1))(k-2).
\end{equation}
\end{prop}

\begin{proof}
Write \(C=C_S\), \(e=e_S\) and \(D(p,q)=2AC(p,q)+Ke(p,q)\).
We induct on \(P+Q\), simultaneously for all row and column sets.
The bound holds for \(M(W,Z)\le1\). Otherwise the apex in
Lemma~\ref{lem:mass} gives a chain of length one of both kinds.
In particular \(P,Q\ge1\) and \(Z\ne\varnothing\).

Suppose first that \(P+Q\le S+1\). Fix \(z_*\in Z\) and split \(W\)
into \(W^1,W^0\) according to the value on \(z_*\).
For each class of mass greater than \(1\), choose an apex for that
class with column set \(Z\). In class \(1\) keep the left child of
its apex, and in class \(0\) keep the right child of its apex,
restricting both rows and columns to that child. By
Lemma~\ref{lem:mass} the retained mass is at least \(2^{-A}\) times
the mass of the class.

In the left restriction a lower chain extends by appending its
apex and \(z_*\). All old columns lie to the left of the apex, and
every row, including the apex, reads \(z_*\) as \(1\).
In the right restriction an upper chain extends by prepending its
apex and \(z_*\). All old columns lie to the right of the apex, and
every row reads \(z_*\) as \(0\). The old lower conditions in the
first extension and the old upper conditions in the second are
unchanged. Thus the respective pairs of bounds become
\((P-1,Q)\) and \((P,Q-1)\), with \(V\le S\) inherited.

Induction bounds the logarithms of the two original class masses
by \(A+D(P-1,Q)\) and \(A+D(P,Q-1)\), respectively. These bounds
also hold for a class of mass at most \(1\). All three excess terms
vanish. Multiplying the class bounds by Lemma~\ref{lem:mass} and
using Lemma~\ref{lem:pascal} gives
\[
 \log M(W,Z)
 \le 2A\bigl(1+C(P-1,Q)+C(P,Q-1)\bigr)
 \le 2AC(P,Q).
\]

Suppose next that \(P+Q\ge S+2\). Apply Lemma~\ref{lem:junction}.
The two classes on its common column set have bounds \((i,Q)\)
and \((P,j)\), respectively, since restriction preserves the other
pure bound and the bound on \(V\). Both sums of parameters are
smaller than \(P+Q\). Row submultiplicativity and induction give
\[
 \log M(W,Z)\le K+D(i,Q)+D(P,j).
\]
Lemma~\ref{lem:pascal} gives \(C(i,Q)+C(P,j)\le C(P,Q)-1\).
We also have
\begin{equation}\label{eq:excess}
 1+e(i,Q)+e(P,j)\le e(P,Q).
\end{equation}
To see this, put \(d=P+Q-S-1\ge1\). If both new excesses vanish,
the left side is \(1\). If just one is positive, it is at most
\(d-1\) since \(i<P\) and \(j<Q\). If both are positive, their sum
is \(i+j+P+Q-2S-2\le d-2\) since \(i+j\le S-1\).
Thus \eqref{eq:excess} pays the full cost \(K\), and the resulting
bound is at most \(2A(C(P,Q)-1)+Ke(P,Q)\le D(P,Q)\).
This completes the induction.

For the full tree without a one-sided \(k\)-ladder, the deletion
of column \(0\) discussed after Definition~\ref{defn:chains} gives
\(V\le k-1\). Take \(P=Q=S=k-1\). Every word of length less than
\(S\) is counted, so \(C_S(S,S)=2^S-1\), while
\(e_S(S,S)=S-1\). The full mass is \((2\lambda)^h\).
Taking logarithms gives \eqref{eq:height}.
\end{proof}

\section{The two height bounds}\label{sec:estimates}

We first use a fixed discount in \eqref{eq:height} and then choose
the discount as a function of \(\epsilon\).

\begin{proof}[Proof of the binary assertion of Theorem~\ref{thm:main}]
It suffices to treat the least integer height in each bound.
For \(h'\ge h\), restrict a relation of height \(h'\) to rows of
length less than \(h\), using \(\widehat\eta=\eta0^{h'-h}\) for
each column \(\eta\in\FF_h\). For these rows,
\(\sigma b\preceq\eta\) if and only if
\(\sigma b\preceq\widehat\eta\). Thus the restriction is a Hodges
relation, and a one-sided ladder lifts with all its side conditions.
For \(k=1\) the root and the column \(10^{h-1}\) suffice.

Let \(k\ge2\) and suppose there is no one-sided \(k\)-ladder.
With \(S=k-1\), take any integer \(u\ge\max\{64,k,t+1\}\).
Then \(\lceil\log k\rceil\le u\),
\(N=1+(k-1)t\le1+(u-1)^2\le u^2\) and
\((k-1)(t+1)\le u^2\). Hence \(L(h,k-1)\le2u+2u^4\le4u^4\).
We shall use the two bounds
\begin{equation}\label{eq:estimates}
 h\log(2\lambda)<A2^k+(A+1+4u^4)k,\qquad u\le2^{u/8}.
\end{equation}
The first follows from \eqref{eq:height}. For the second,
\(64\le u\le71\) gives \(u<256\le2^{u/8}\), and the induction
in increments of eight follows from
\(u+8\le2u\le2^{(u+8)/8}\).

At height \(h=2^{60+k}\) we have \(t=k+61\), so take \(u=k+62\).
Choose \(\lambda=1/\sqrt2\). Then \(\log(2\lambda)=1/2\) and
\(A=\log(1+\sqrt2)<3/2\), since
\((1+\sqrt2)^2=3+2\sqrt2<6<8\). By \eqref{eq:estimates},
\[
 2^{60+k}<3\cdot2^k+(5+8u^4)k
          \le3\cdot2^k+13u^5.
\]
Since \(2^{60}-3\ge2^{59}\), this gives
\(2^{u-3}=2^{59+k}<13u^5\). Consequently
\(2^u<104u^5<2^{7+5u/8}\le2^u\), a contradiction.

For the second bound it suffices to take \(0<\epsilon\le1\), since
the case \(\epsilon=1\) covers all larger \(\epsilon\).
Let \(k\ge k_\epsilon\) and \(h=\lceil(2+\epsilon)2^k\rceil\).
Then \(h+1\le3\cdot2^k+2\le4\cdot2^k\), so \(t\le k+2\) and we
may take \(u=k+3\ge64\).

Put \(x=\epsilon/8\) and \(\lambda=(1+x)/2\).
We have \(2\lambda=1+x\) and
\(\lambda/(1-\lambda)=(1+x)/(1-x)\le9/7<2\), so \(0<A<1\).
Integration gives
\(-\ln(1-x)=\int_0^x(1-s)^{-1}\,ds\le x/(1-x)\) and
\(\ln(1+x)=\int_0^x(1+s)^{-1}\,ds\ge x/(1+x)\). Therefore
\[
 \frac{A}{\log(1+x)}
 =1+\frac{-\ln(1-x)}{\ln(1+x)}
 \le1+\frac{1+x}{1-x}
 =\frac2{1-x}\le2+\frac{\epsilon}{2}.
\]
The last inequality follows from
\((2+\epsilon/2)(1-\epsilon/8)
=2+\epsilon/4-\epsilon^2/16\ge2\).

Since \(f(t)=\log(1+t)\) has \(f''(t)=-1/((1+t)^2\ln 2)<0\),
its graph lies above the chord from \((0,0)\) to \((1,1)\).
Thus \(\log(1+x)\ge x=\epsilon/8\).
Since \((2+4u^4)k\le6u^5\), division in \eqref{eq:estimates} gives
\[
 (2+\epsilon)2^k\le h
 <(2+\epsilon/2)2^k+\frac{48u^5}{\epsilon}.
\]
It follows that \(2^k<96u^5/\epsilon^2\).
But \(96u^5<2^{7+5(k+3)/8}=2^{(71+5k)/8}\) by
\eqref{eq:estimates}. Taking logarithms gives
\(3k<71+16\log(1/\epsilon)\), contrary to the definition of
\(k_\epsilon\). This proves the binary assertion and completes
the proof of Theorem~\ref{thm:main}.
\end{proof}

\section*{Acknowledgements}

The original argument was obtained with the assistance of the Danus
system, an automated proof-search and verification system.
The revision of the argument and its exposition was AI-assisted.

\end{document}